\documentclass[10pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{caption}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\hypersetup{pdftitle={Horizontal contacts and a lower bound of 35/13 for piercing triangle-free families of rectangles},
pdfauthor={Yu-Fan Wu, Wu-Sung Yao}}

\newif\ifjones \jonestrue
\newif\ifchiremark \chiremarktrue

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{thmA}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathcal T}
\newcommand{\Rm}{\mathcal R}
\newcommand{\K}{\mathcal K}
\newcommand{\Hc}{\mathcal H}
\newcommand{\Vc}{\mathcal V}
\newcommand{\Nc}{\mathcal N}
\newcommand{\tm}[1]{\mathrm{#1}}
\newcommand{\TW}{\mathrm{TW}}
\title{Horizontal contacts and a lower bound of $35/13$\\ for piercing triangle-free families of rectangles}
\author{Yu-Fan Wu$^{\mathrm{a}}$ and Wu-Sung Yao$^{\mathrm{a},*}$\\[4pt]
\small $^{\mathrm{a}}$Department of Mechatronics Engineering, National Kaohsiung University of Science and Technology,\\
\small No.~1, Daxue Rd., Yanchao Dist., Kaohsiung City 824005, Taiwan\\[2pt]
\small $^{*}$Corresponding author (Telephone: 886-7-6011000-37616, E-mail: \texttt{wsyao@nkust.edu.tw})\\
\small E-mail addresses: \texttt{i113102101@nkust.edu.tw} (Y.-F. Wu), \texttt{wsyao@nkust.edu.tw} (W.-S. Yao)}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A \emph{horizontal-contact family} is a finite family of axis-parallel rectangles with pairwise disjoint interiors in which any two intersecting members meet in a horizontal segment of positive length; its contact graphs form the class 2-CBU of Gon\c{c}alves, Limouzy and Ochem. Let $\beta$ be the supremum of $|\T|/\nu(\T)$ over such families, where $\nu$ is the packing number. We give explicit families $\Rm_m$ with $|\Rm_m|=32+35m$ and $\nu(\Rm_m)=12+13m$, so $\beta\ge35/13$. Via the crossing operation of Bal this yields triangle-free families of rectangles with $\tau\ge\nu^*\ge(35/13-\varepsilon)\nu$, improving the previous lower bound $5/2$; moreover $\beta$ equals the supremum of the rectangle-to-port ratios of the packages of Ajwani, Gajjala, Raman and Ray, which answers their question on packages of ratio at least $5/2$. A computer-assisted proof with checkable certificates shows $35\nu\ge13|\T|+4$ whenever every vertical line meets at most $8$ members, so $35/13$ is exact under this restriction. We also give an explicit certified triangle-free family of $17{,}940{,}188$ rectangles with $\tau/\nu\ge4891/1834>8/3$.\ifjones{} Finally, the Jones graphs $J_i$ are not in 2-CBU for $i\ge2$.\fi
\end{abstract}


\section{Introduction}

For a finite family $\F$ of closed axis-parallel rectangles, $\nu(\F)$ is the largest number of pairwise disjoint members, $\tau(\F)$ the least number of points meeting all members, and $\nu^*(\F)$ the fractional packing number (the value of the clique LP), so $\nu\le\nu^*\le\tau$. Wegner~\cite{Wegner1965} conjectured $\tau\le2\nu-1$, and Gy\'arf\'as and Lehel~\cite{GyarfasLehel1985} asked whether $\tau=O(\nu)$, which Zerbib~\cite{Zerbib2026} has proved. Ajwani, Gajjala, Raman and Ray~\cite[Theorem~1.1]{AGRR2026} disproved Wegner's conjecture with \emph{triangle-free} families (no point in three members) having $\tau\ge\nu^*\ge(5/2-\varepsilon)\nu$, and proved $\nu^*\le3\nu$ for triangle-free families~\cite[Theorem~1.2]{AGRR2026}; Bal~\cite{Bal2026} reached the same value $5/2$ by a recursive crossing construction. For general families an anonymous preprint~\cite[Theorem~2]{Anon2026} raised the lower bound to $9/2$. For triangle-free families the best lower bound known to us was $5/2$.

\begin{definition}
A \emph{horizontal-contact family} is a finite family $\T$ of closed axis-parallel rectangles of positive width and height with pairwise disjoint interiors, in which any two intersecting members meet in a horizontal segment of positive length (corner contacts and vertical contacts are excluded). Its contact graph is $G(\T)$, so $\nu(\T)=\alpha(G(\T))$. Let $\beta=\sup|\T|/\nu(\T)$ over all nonempty horizontal-contact families, and let the \emph{width} $w(\T)$ be the largest number of members met by one vertical line.
\end{definition}

For $d=2$ the class $d$-CBU of~\cite[Section~2]{GLO2024} consists of the graphs whose vertices are interior-disjoint axis-parallel rectangles ``only allowed to intersect on a $(d-1)$-dimensional box orthogonal to $e_1$''; after a rotation these are exactly the contact graphs of horizontal-contact families. Such graphs are planar and triangle-free, so $\beta\le3$ by the bound $\alpha\ge(n+1)/3$ of Steinberg and Tovey~\cite{SteinbergTovey1993}. Without the restriction on directions, every triangle-free planar graph is a rectangle contact graph~\cite{KNU2015}, and contact graphs of interior-disjoint rectangles are $6$-colourable~\cite[Corollary~6]{DMW2016}.

\begin{thmA}\label{thm:A}
For every $m\ge0$ there is a horizontal-contact family $\Rm_m$ with integer coordinates and
\[
|\Rm_m|=32+35m,\qquad \nu(\Rm_m)=12+13m,\qquad \Delta(G(\Rm_m))=4,\qquad w(\Rm_m)=6 .
\]
Hence $35\,\nu(\Rm_m)-13\,|\Rm_m|=4$ for all $m$, and $\beta\ge35/13$.
\end{thmA}

\begin{corollary}\label{cor:tf}
For every $\varepsilon>0$ there is a triangle-free family $\F$ of rectangles with integer coordinates and $\tau(\F)\ge\nu^*(\F)\ge(35/13-\varepsilon)\,\nu(\F)$. Moreover, the supremum of $n/k$ over the horizontal $(n,k)$-packages of~\cite[Definition~2.1]{AGRR2026} with ports of positive width equals $\beta$, hence is at least $35/13$.
\end{corollary}

The second statement answers the question ``Is there a finite package with rectangles to port ratio exactly $5/2$ or larger?''~\cite[Section~7]{AGRR2026}, and shows that the package method yields exactly $\beta$.

\begin{thmA}[computer-assisted]\label{thm:B}
Every nonempty horizontal-contact family $\T$ with $w(\T)\le8$ satisfies $35\,\nu(\T)\ge13\,|\T|+4$. Hence the supremum of $|\T|/\nu(\T)$ over horizontal-contact families of width at most $8$ is $35/13$; it is not attained, and the constant $4$ is attained by every $\Rm_m$.
\end{thmA}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:A}

Let $P$, $B$, $C$ be the blocks of $7$, $35$ and $25$ rectangles $\tm p_i$, $\tm b_i$, $\tm c_i$ listed in Table~\ref{tab:coords} (Appendix~\ref{app:coords}), let $v=(70,13)$, $B_j=B+jv$, and
\[
\Rm_m=P\cup B_0\cup\dots\cup B_{m-1}\cup(C+mv),\qquad |\Rm_m|=32+35m .
\]
From the table:
(F1) members of $B$ and $C$ have left endpoint $\ge9$ and bottom $\ge1$; right endpoints are $\le106$ in $B$ and $\le60$ in $C$;
(F2) with $F_0=(\tm p_3,\tm p_6,\tm p_5,\tm p_7,\tm p_1)$ and $F^B=(\tm b_{32},\tm b_{34},\tm b_{33},\tm b_{35},\tm b_{23})$ (bottom to top), members of $P\setminus F_0$ have right endpoint $\le6$ and members of $B\setminus F^B$ have right endpoint $\le78$;
(F3) members of $F_0$ and of $F^B-v$ have left endpoint $<9$, and position by position they have the same right endpoints $(28,14,10,16,36)$ and the same $y$-projections, except that the bottom ones have $y$-projections $[0,1]$ and $[-7,1]$.

Let $\Rm^{(j)}=P\cup B_0\cup\dots\cup B_{j-1}$, with \emph{interface} $F_j=F^B+(j-1)v\subseteq B_{j-1}$ for $j\ge1$ (and $F_0$ for $j=0$), members $F_j(1),\dots,F_j(5)$ from bottom to top, and let $U_j$ be the next block of $\Rm_m$ ($B_j$ if $j<m$, $C+mv$ if $j=m$).

\begin{lemma}\label{lem:local}
A member of $\Rm^{(j)}$ meeting a member of $U_j$ lies in $F_j$, and for $R\in U_j$ the set $F_j(i)\cap R$ is the translate by $jv$ of $F_0(i)\cap(R-jv)$. Members of non-consecutive blocks are disjoint.
\end{lemma}

\begin{proof}
By (F1) members of $U_j$ have left endpoint $\ge9+70j$. By (F2) and (F1), all members of $\Rm^{(j)}\setminus F_j$ have right endpoint $<9+70j$ (members of $B_{j-1}\setminus F_j$ at most $78+70(j-1)$, members of earlier blocks at most $106+70(j-2)$, members of $P$ at most $36$); this also gives the last statement. For $r=F_j(i)$, $j\ge1$, let $r'=r-jv$ and $R'=R-jv$. By (F3), $\min X_{r'}<9\le\min X_{R'}$, so $X_{r'}\cap X_{R'}$ depends only on $\max X_{r'}$, which equals $\max X_{F_0(i)}$; and $Y_{r'}\cap Y_{R'}=Y_{F_0(i)}\cap Y_{R'}$, since the only difference is below height $1$ and $Y_{R'}\subseteq[1,\infty)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\emph{Geometry.} By Lemma~\ref{lem:local}, every intersecting pair of $\Rm_m$ lies in one block or joins $F_j$ to $U_j$, and its intersection is a translate of the intersection of a pair of $\Rm_0$ or $\Rm_1$. Checking all pairs of $\Rm_0$ and $\Rm_1$ shows that every $\Rm_m$ is a horizontal-contact family. The degree of a member depends only on its block type and the types of the preceding and the following block, and a vertical line meets at most two consecutive blocks (their $x$-ranges are $[0,36]$, $[9,106]+70j$, $[9,60]+70m$); all these local situations occur in $\Rm_0,\dots,\Rm_3$, where direct computation gives $\Delta=4$ and $w=6$.

\emph{Transfer.} For $S\subseteq\{1,\dots,5\}$ let $g_j(S)$ be the largest $|I|$ over independent sets $I$ of $G(\Rm^{(j)})$ with $I\cap F_j=\{F_j(i):i\in S\}$ ($-\infty$ if none). Each interface induces the path $F_j(1)F_j(2)F_j(3)$ plus the edge $F_j(4)F_j(5)$, so exactly $15$ sets $S$, the \emph{interface states}, have $g_j(S)>-\infty$. Exhaustive computation on $P$ ($7$ members) and on $P\cup B_0$ ($42$ members) gives Table~\ref{tab:g}; in particular
\begin{equation}\label{eq:g1}
g_1=g_0+13\quad\text{on all $15$ interface states.}
\end{equation}

\begin{table}[ht]
\centering\small
\caption{Interface values of $P$ ($g_0$) and of $P\cup B_0$ ($g_1$); $S$ is written as a string of positions.}\label{tab:g}
\setlength{\tabcolsep}{3.1pt}
\begin{tabular}{@{}lccccccccccccccc@{}}
\toprule
$S$ & $\emptyset$ & $1$ & $2$ & $3$ & $4$ & $5$ & $13$ & $14$ & $15$ & $24$ & $25$ & $34$ & $35$ & $134$ & $135$\\
\midrule
$g_0(S)$ & $1$ & $2$ & $2$ & $2$ & $2$ & $2$ & $2$ & $3$ & $2$ & $3$ & $3$ & $3$ & $3$ & $3$ & $3$\\
$g_1(S)$ & $14$ & $15$ & $15$ & $15$ & $15$ & $15$ & $15$ & $16$ & $15$ & $16$ & $16$ & $16$ & $16$ & $16$ & $16$\\
\bottomrule
\end{tabular}
\end{table}

By Lemma~\ref{lem:local}, all edges between $\Rm^{(j)}$ and $B_j$ join $F_j$ to $B_j$, and $F_{j+1}\subseteq B_j$. Hence for $j<m$
\[
g_{j+1}(S')=\max\bigl\{g_j(S)+|J|\bigr\},
\]
over interface states $S$ and independent $J\subseteq B_j$ with $J\cap F_{j+1}=\{F_{j+1}(i):i\in S'\}$ and no edge between $\{F_j(i):i\in S\}$ and $J$. The data entering this formula (the graph of $B_j$, the position of $F_{j+1}$ in it, and the edges from $F_j(1),\dots,F_j(5)$ to $B_j$) are, by Lemma~\ref{lem:local} and translation, the same for every $j$. So $g_{j+1}=\Phi(g_j)$ for one fixed map $\Phi$ with $\Phi(g+c\mathbf1)=\Phi(g)+c\mathbf1$, and~\eqref{eq:g1} gives $g_j=g_0+13j\mathbf1$ by induction. Similarly $\nu(\Rm_m)=\Psi(g_m)$ for a fixed map $\Psi$ (maximise $g_m(S)+|J|$ over independent $J\subseteq C+mv$ with no edge to $\{F_m(i):i\in S\}$) with $\Psi(g+c\mathbf1)=\Psi(g)+c$, and $\Psi(g_0)=\nu(\Rm_0)=12$ by exhaustive computation. Thus $\nu(\Rm_m)=12+13m$, and $35(12+13m)-13(32+35m)=4$.
\end{proof}

All finite computations above involve at most $137$ rectangles. As an independent check, $\nu(\Rm_m)=12+13m$ was also obtained for $m\le3$ directly from the coordinates by two exact methods, a left-to-right sweep and a branch-and-bound search. Note $3|\Rm_m|-8\nu(\Rm_m)=m$; e.g.\ $|\Rm_1|/\nu(\Rm_1)=67/25>8/3$. Maximum degree $4$ is needed for this: triangle-free planar graphs of maximum degree at most $3$ have $\alpha\ge3n/8$ by Heckman and Thomas~\cite{HeckmanThomas2006} (see~\cite[Section~1]{DSV2015}), so families with $\Delta\le3$ have $|\T|\le\frac83\nu(\T)$; for comparison, Staton~\cite{Staton1979} gives $\alpha\ge5n/14$ for all triangle-free graphs of maximum degree at most $3$.

\section{Triangle-free families and packages}\label{sec:red}

\begin{theorem}\label{thm:reduction}
For every nonempty horizontal-contact family $\T$ and every $\varepsilon>0$ there is a triangle-free family $\F$ with integer coordinates and $\tau(\F)\ge\nu^*(\F)\ge(|\T|/\nu(\T)-\varepsilon)\,\nu(\F)$.
\end{theorem}

\begin{theorem}\label{thm:packages}
(a) Every horizontal $(n,k)$-package with ports of positive width satisfies $n\le\beta k$. (b) For every nonempty horizontal-contact family $\T$ and $s\ge1$ there is a horizontal $(s|\T|,(s+1)\nu(\T))$-package with ports of positive width. Hence the supremum of $n/k$ over such packages equals $\beta$.
\end{theorem}

Both are proved in Appendix~\ref{app:red}: one reflects $\T$ in the diagonal, places $s$ copies with interleaved $x$-coordinates and $(s+1)\nu(\T)$ marks satisfying a Hall condition (Lemma~\ref{lem:prefix}), and applies one horizontal--vertical crossing in the sense of Bal~\cite[Section~7]{Bal2026}, which is the grid composition of~\cite[Theorem~4.1]{AGRR2026}; (a) follows from a contact representation lemma for rectangles with private vertical transversals (Lemma~\ref{lem:private}). Corollary~\ref{cor:tf} follows from Theorems~\ref{thm:A},~\ref{thm:reduction} and~\ref{thm:packages}. For instance, (b) with $\T=\Rm_1$ gives packages of ratio $67s/(25(s+1))$, which exceeds $5/2$ for $s\ge14$.

\section{Width at most $8$: Theorem~\ref{thm:B}}\label{sec:B}

Sweep a horizontal-contact family $\T$ from left to right, inserting a member at its left endpoint and removing it at its right endpoint (insertions first at equal $x$; a member ending and a member starting at the same $x$ cannot overlap in $y$, as their contact would be a corner or vertical contact). At each moment the $k\le w(\T)$ active members are ordered from bottom to top, and the \emph{geometric state} is $(k,b)$, where bit $j$ of $b$ records whether active members $j,j+1$ touch: a new member can touch only its two active neighbours, cannot enter between touching members, and non-touching active members never touch later. With $H$ the inserted and $A$ the active members, the \emph{value vector} is $g(S)=35\,\alpha(G(H)-(A\setminus S))-13|H|$ for $S\subseteq A$. Removing an active member $a$ gives $g'(S)=g(S\cup\{a\})$ for $S\subseteq A\setminus\{a\}$. Inserting a member $h$ whose active neighbours form $N(h)\subseteq A$ gives, for $S\subseteq A\cup\{h\}$, $g'(S)=g(S)-13$ if $h\notin S$ and $g'(S)=\max\{g(S\setminus\{h\}),\,35+g(S\setminus(\{h\}\cup N(h)))\}-13$ if $h\in S$. These maps are built from coordinate selection, addition of constants and maxima, hence monotone; reflection in a horizontal line commutes with them. A \emph{certificate} for width $w$ is a finite set $\mathcal L$ of labels $(k,b,g)$, $k\le w-1$; a vector is \emph{covered} if some label in the same state is componentwise at most it, possibly after reflection. The checker verifies: (a) the empty initial vector is covered; (b) every transition result of every label is covered, where a transition is a removal, an insertion if $k\le w-2$, or an insertion followed by any removal if $k=w-1$; (c) every transition result with $k=0$ has value at least $4$. By induction along the sweep, using monotonicity, every actual vector dominates a label, so the final value $35\nu(\T)-13|\T|$ is at least $4$. We generated certificates for $w=6,7,8$ by a dominance closure without any pruning, and checked them with a separate program written in standard C from a mathematical specification, independently of the generating program. They have $15{,}764$, $423{,}714$ and $17{,}005{,}906$ labels and $1{,}408{,}593$, $54{,}819{,}443$ and $3{,}005{,}035{,}033$ checked transitions; all satisfy (a)--(c), with minimum value exactly $4$. The specification, the certificates and the checker are openly available (see Data availability); SHA-256 values are listed in Appendix~\ref{app:sha}. The case $w=8$ proves Theorem~\ref{thm:B}.

\section{An explicit family}\label{sec:example}

Let $T$ be the reflection of $\Rm_1$ in the diagonal ($67$ members, $\nu=25$), and let $P$ consist of $73$ copies of $T$ with interleaved $x$-endpoints as in Lemma~\ref{lem:prefix} ($|P|=4891$). Instead of $74\cdot25=1850$ marks we use $q=1834$ marks such that every member has a nonempty run of labels, members sharing a mark are disjoint, and $\nu(\{R\in P:X(R)\subseteq J\})\le|J|$ for all $1{,}682{,}695$ runs $J$ of consecutive marks (which implies the Hall condition, as labels are runs). The crossed family $\F=C(P)$ of Appendix~\ref{app:red} has $|\F|=2\cdot1834\cdot4891=17{,}940{,}188$ rectangles, is triangle-free, and has $\nu(\F)\le q^2=3{,}363{,}556$; a perfect matching by intersecting pairs and the weight $1/2$ give $\tau(\F)=\nu^*(\F)=8{,}970{,}094$. Hence
\[
\tau(\F)/\nu(\F)\ \ge\ \frac{4891}{1834}=\frac83+\frac1{5502}>\frac83 .
\]
A checker using only the Python standard library reads $P$ and the marks, verifies the Hall condition on all runs and the crossing-rule premise for all $8{,}970{,}094$ (member, mark) pairs, checks that $\F=C(P)$, computes the maximum depth of the closed rectangles by an exact sweep ($=2$), and checks the matching. The certificate files and the checker are openly available (see Data availability); SHA-256 values are listed in Appendix~\ref{app:sha}.

\ifjones
\section{Jones graphs are not in 2-CBU}\label{sec:jones}

The Jones graphs~\cite{Jones1984} are, as defined in~\cite[proof of Theorem~40]{GLO2024}: $J_1=a_1b_1c_1de$ is a $5$-cycle, and $J_{i+1}$ adds $a_{i+1},b_{i+1},c_{i+1}$ with $N(a_{i+1})=\{b_i,b_{i+1}\}$, $N(b_{i+1})=\{a_{i+1},c_{i+1}\}$, $N(c_{i+1})=\{a_i,c_i,b_{i+1}\}$. They lie in CBU~\cite[proof of Theorem~40]{GLO2024}, and~\cite{GLO2024} remarks that for large $i$ they ``seem to not be in 2-CBU''.

\begin{lemma}\label{lem:jones}
No graph in 2-CBU contains as a subgraph a $4$-cycle $v_1v_2v_3v_4$ together with walks $v_1pqv_3$ and $v_2rsv_4$ of length $3$. Hence $J_i\notin$ 2-CBU for all $i\ge2$.
\end{lemma}

\begin{proof}
Take a horizontal-contact family realising the graph: the rectangles are non-degenerate (positive width and height), every contact is a horizontal segment of positive length, and non-adjacent members are disjoint. Write $Y_u=[y^-(u),y^+(u)]$. Adjacent $u,v$ satisfy exactly one of $y^+(u)=y^-(v)$, $y^+(v)=y^-(u)$; orient the edge upwards. Then $y^-$ increases along arcs, so the orientation is acyclic.

\emph{Claim 1: in every $4$-cycle two opposite vertices have equal $y$-projections.} (i) If $v_1,v_3$ are sources and $v_2,v_4$ sinks, all four contacts lie on one horizontal line $\ell$; $v_1,v_3$ lie below $\ell$ with $y$-projections overlapping in positive length, so their $x$-projections have disjoint interiors, and they cannot share an endpoint (that would be a vertical contact); so, say, $\max X_{v_1}<\min X_{v_3}$. Both $X_{v_2},X_{v_4}$ meet $X_{v_1}$ and $X_{v_3}$, hence contain $[\max X_{v_1},\min X_{v_3}]$, and $v_2,v_4$ have bottoms on $\ell$, so their interiors meet; a contradiction. (ii) A source $s$ adjacent to a sink $t$ with directed path $s\,a\,b\,t$ gives $y^-(t)=y^+(s)<y^+(a)<y^+(b)=y^-(t)$, impossible. (iii) If a source $s$ and a sink $t$ are opposite, the two middle vertices $a,b$ have $y^-(a)=y^+(s)=y^-(b)$ and $y^+(a)=y^-(t)=y^+(b)$.

\emph{Claim 2: if $u\ne v$ and $Y_u=Y_v=[p,q]$, there is no walk $u\,x\,y\,v$.} Each of $x,y$ has $y^-=q$ (and then $y^+>q$) or $y^+=p$ (and then $y^-<p$). In all four combinations neither $y^+(x)=y^-(y)$ nor $y^+(y)=y^-(x)$ holds, so $x\not\sim y$.

Claims 1 and 2 give the first statement. In $J_2$ the $4$-cycle $a_1b_1c_1c_2$ with the walks $a_1\,e\,d\,c_1$ and $b_1\,a_2\,b_2\,c_2$ is such a configuration, and $J_2\subseteq J_i$ for $i\ge2$.
\end{proof}

Only case (i) uses two-dimensional geometry. This is consistent with $J_i\in$ CBU: in the labelling of~\cite[proof of Theorem~40]{GLO2024} the $4$-cycle $a_1b_1c_1c_2$ of $J_2$ has the two sources $a_1,c_1$ and the two sinks $b_1,c_2$, which is exactly case (i). On the other hand $J_1=C_5\in$ 2-CBU~\cite[Theorem~11]{GLO2024}.
\fi

\ifchiremark
\section{A remark on colouring}\label{sec:chi}

We record the following consequence of existing results. For $\F$ in~\cite[Theorem~2]{Anon2026} with $\nu^*(\F)\ge(9/2-o(1))\nu(\F)$, the replication of~\cite[Lemma~4]{Anon2026} gives families $\mathcal G_q$ with $\nu(\mathcal G_q)\le\nu(\F)$, depth at most $q$ and $|\mathcal G_q|/q\to\nu^*(\F)$. In an intersection graph of rectangles $\nu=\alpha$ and the depth equals $\omega$~\cite[Section~2]{Anon2026}, and $\chi\ge\chi_f\ge|V|/\alpha$; hence there are rectangle intersection graphs with $\chi\ge(9/2-\varepsilon)\,\omega$ for every $\varepsilon>0$. The best previously stated lower bound was $\chi=3\omega$, due to Kostochka~\cite{Kostochka2004} (see~\cite{ChalermsookWalczak2021}). Related results: Keller~\cite{Keller2026} uses a tiling of the same kind to show $\mathrm{HD}_{\mathrm{rect}}(p,2)\ge(9/2-o(1))p$; Keller and Zerbib~\cite{KellerZerbib2026} use replication with $\chi_f\ge|V|/\alpha$ for boxes; and Gajjala, Khan, Raman and Ray~\cite{GKRR2026} prove $\chi=O(\omega)$ for rectangles.
\fi

\section{Open problems}\label{sec:open}

\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item Is $\beta=35/13$, i.e.\ $35\nu(\T)\ge13|\T|$ (or even $\ge13|\T|+4$) for all horizontal-contact families? Theorem~\ref{thm:B} gives this for width at most $8$.
\item Upper bounds. Appendix~\ref{app:upper} proves that contact graphs of horizontal-contact families contain no reduced Thomas--Walls graph $\TW'_3$, so~\cite[Theorem~2]{DvorakVenters2019} gives $\beta\le3/(1+\gamma_3)<3$ for the (non-explicit) constant $\gamma_3>0$ there, and that every triangle-free family satisfies $\tau\le\frac{3+\beta}{2}\nu$. Hence $\tau\le(3-\varepsilon_0)\nu$ with $\varepsilon_0=(3-\beta)/2>0$. What is the true value of $\sup\tau/\nu$, and of $\sup\nu^*/\nu$, over triangle-free families? Both lie in $[\beta,(3+\beta)/2]$.
\item Problem~41 of~\cite{GLO2024} asks whether $\chi_f\le c$ on 2-CBU for some $c<3$. Since $\chi_f\ge|V|/\alpha$, Theorem~\ref{thm:A} shows that any such $c$ satisfies $c\ge35/13$; the problem remains open, as $\beta<3$ bounds $|V|/\alpha$ but not $\chi_f$. (Every triangle-free planar graph has $\chi_f\le3-3/(3n+1)$~\cite{DSV2015}.)
\end{enumerate}

\section*{CRediT authorship contribution statement}
Yu-Fan Wu: Conceptualization, Methodology, Software, Validation, Formal analysis, Investigation, Data curation, Visualization, Writing -- original draft. Wu-Sung Yao: Methodology, Validation, Supervision, Resources, Project administration, Writing -- review \& editing.

\section*{Declaration of competing interest}
The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\section*{Data availability}
The coordinates of $\Rm_m$ are given in Appendix~\ref{app:coords}. The specification, the width certificates, the certificate of the explicit family, the checkers, a script for the finite computations used in the proof of Theorem~\ref{thm:A} and a script for the checks of Section~\ref{sec:jones} are openly available on Zenodo at \doi{10.5281/zenodo.25406946}.

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}
Y.-F. Wu formulated the questions studied here and chose the triangle-free direction. The large language model GPT-6.3 (Astra), run through the Codex CLI, was used to search for the families $\Rm_m$, to carry out the exhaustive analyses for widths $6$ and $7$, and to check derivations adversarially; the authors reworked its output into the proofs given here. Y.-F. Wu proved the transfer argument for all $m$ and checked the proofs. W.-S. Yao took part in the derivations and in the discussion of the ideas, revised the manuscript and checked the results. Claude (Anthropic; mainly Claude Opus~5.5, with partial use of Claude Fable and Claude Sonnet) was used to write the independent verification programs and the certificate checkers, to generate the width-$8$ certificates and the certificate of the explicit family, for literature and priority searches, and for drafting and language editing; the authors revised the text. The authors take full responsibility for the content.

\section*{Acknowledgements}
This research did not receive any specific grant from funding agencies in the public, commercial, or not-for-profit sectors.

\bibliographystyle{plain}
\bibliography{refs}

\appendix
\makeatletter
\renewcommand\@seccntformat[1]{Appendix~\csname the#1\endcsname.\quad}
\makeatother
\section{Coordinates of $P$, $B$, $C$}\label{app:coords}

Table~\ref{tab:coords} lists the blocks $P$, $B$, $C$ used in Section~\ref{sec:A}; Figure~\ref{fig:R1} shows the family $\Rm_1$ built from them.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{2.6pt}
\captionof{table}{Rectangles $[a,b]\times[c,d]$ of the blocks $P$, $B$, $C$.}\label{tab:coords}
\begin{tabular}{@{}lrrrr@{\hspace{10pt}}lrrrr@{\hspace{10pt}}lrrrr@{\hspace{10pt}}lrrrr@{}}
\toprule
 & $a$ & $b$ & $c$ & $d$ & & $a$ & $b$ & $c$ & $d$ & & $a$ & $b$ & $c$ & $d$ & & $a$ & $b$ & $c$ & $d$\\
\midrule
$\mathrm{p}_{1}$ & $0$ & $36$ & $10$ & $12$ & $\mathrm{b}_{11}$ & $29$ & $62$ & $12$ & $19$ & $\mathrm{b}_{28}$ & $63$ & $70$ & $12$ & $14$ & $\mathrm{c}_{10}$ & $27$ & $60$ & $1$ & $3$\\
$\mathrm{p}_{2}$ & $1$ & $4$ & $1$ & $7$ & $\mathrm{b}_{12}$ & $31$ & $38$ & $8$ & $10$ & $\mathrm{b}_{29}$ & $65$ & $66$ & $14$ & $19$ & $\mathrm{c}_{11}$ & $29$ & $60$ & $12$ & $13$\\
$\mathrm{p}_{3}$ & $2$ & $28$ & $0$ & $1$ & $\mathrm{b}_{13}$ & $33$ & $40$ & $5$ & $8$ & $\mathrm{b}_{30}$ & $67$ & $76$ & $20$ & $23$ & $\mathrm{c}_{12}$ & $31$ & $38$ & $8$ & $10$\\
$\mathrm{p}_{4}$ & $3$ & $6$ & $7$ & $10$ & $\mathrm{b}_{14}$ & $35$ & $46$ & $4$ & $5$ & $\mathrm{b}_{31}$ & $69$ & $72$ & $14$ & $20$ & $\mathrm{c}_{13}$ & $33$ & $40$ & $5$ & $8$\\
$\mathrm{p}_{5}$ & $5$ & $10$ & $2$ & $7$ & $\mathrm{b}_{15}$ & $37$ & $54$ & $10$ & $11$ & $\mathrm{b}_{32}$ & $71$ & $98$ & $6$ & $14$ & $\mathrm{c}_{14}$ & $35$ & $46$ & $4$ & $5$\\
$\mathrm{p}_{6}$ & $7$ & $14$ & $1$ & $2$ & $\mathrm{b}_{16}$ & $39$ & $42$ & $8$ & $10$ & $\mathrm{b}_{33}$ & $73$ & $80$ & $15$ & $20$ & $\mathrm{c}_{15}$ & $37$ & $52$ & $10$ & $11$\\
$\mathrm{p}_{7}$ & $8$ & $16$ & $9$ & $10$ & $\mathrm{b}_{17}$ & $41$ & $44$ & $6$ & $8$ & $\mathrm{b}_{34}$ & $75$ & $84$ & $14$ & $15$ & $\mathrm{c}_{16}$ & $39$ & $42$ & $8$ & $10$\\
$\mathrm{b}_{1}$ & $9$ & $12$ & $7$ & $9$ & $\mathrm{b}_{18}$ & $43$ & $48$ & $5$ & $6$ & $\mathrm{b}_{35}$ & $77$ & $86$ & $22$ & $23$ & $\mathrm{c}_{17}$ & $41$ & $44$ & $6$ & $8$\\
$\mathrm{b}_{2}$ & $11$ & $18$ & $3$ & $7$ & $\mathrm{b}_{19}$ & $45$ & $50$ & $3$ & $4$ & $\mathrm{c}_{1}$ & $9$ & $12$ & $7$ & $9$ & $\mathrm{c}_{18}$ & $43$ & $48$ & $5$ & $6$\\
$\mathrm{b}_{3}$ & $13$ & $26$ & $2$ & $3$ & $\mathrm{b}_{20}$ & $47$ & $52$ & $6$ & $10$ & $\mathrm{c}_{2}$ & $11$ & $18$ & $3$ & $7$ & $\mathrm{c}_{19}$ & $45$ & $54$ & $3$ & $4$\\
$\mathrm{b}_{4}$ & $15$ & $30$ & $8$ & $9$ & $\mathrm{b}_{21}$ & $49$ & $56$ & $4$ & $6$ & $\mathrm{c}_{3}$ & $13$ & $26$ & $2$ & $3$ & $\mathrm{c}_{20}$ & $47$ & $50$ & $6$ & $10$\\
$\mathrm{b}_{5}$ & $17$ & $20$ & $7$ & $8$ & $\mathrm{b}_{22}$ & $51$ & $60$ & $11$ & $12$ & $\mathrm{c}_{4}$ & $15$ & $30$ & $8$ & $9$ & $\mathrm{c}_{21}$ & $49$ & $55$ & $4$ & $6$\\
$\mathrm{b}_{6}$ & $19$ & $22$ & $5$ & $7$ & $\mathrm{b}_{23}$ & $53$ & $106$ & $23$ & $25$ & $\mathrm{c}_{5}$ & $17$ & $20$ & $7$ & $8$ & $\mathrm{c}_{22}$ & $51$ & $56$ & $11$ & $12$\\
$\mathrm{b}_{7}$ & $21$ & $24$ & $3$ & $5$ & $\mathrm{b}_{24}$ & $55$ & $58$ & $6$ & $11$ & $\mathrm{c}_{6}$ & $19$ & $22$ & $5$ & $7$ & $\mathrm{c}_{23}$ & $53$ & $58$ & $6$ & $11$\\
$\mathrm{b}_{8}$ & $23$ & $32$ & $5$ & $8$ & $\mathrm{b}_{25}$ & $57$ & $78$ & $3$ & $6$ & $\mathrm{c}_{7}$ & $21$ & $24$ & $3$ & $5$ & $\mathrm{c}_{24}$ & $57$ & $60$ & $3$ & $6$\\
$\mathrm{b}_{9}$ & $25$ & $34$ & $3$ & $5$ & $\mathrm{b}_{26}$ & $59$ & $68$ & $19$ & $20$ & $\mathrm{c}_{8}$ & $23$ & $32$ & $5$ & $8$ & $\mathrm{c}_{25}$ & $59$ & $60$ & $6$ & $12$\\
$\mathrm{b}_{10}$ & $27$ & $74$ & $1$ & $3$ & $\mathrm{b}_{27}$ & $61$ & $64$ & $6$ & $12$ & $\mathrm{c}_{9}$ & $25$ & $34$ & $3$ & $5$ & &&&&\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.105cm,y=0.26cm]
\draw[thin] (0,10) rectangle (36,12);
\draw[thin] (1,1) rectangle (4,7);
\draw[thin] (2,0) rectangle (28,1);
\draw[thin] (3,7) rectangle (6,10);
\draw[thin] (5,2) rectangle (10,7);
\draw[thin] (7,1) rectangle (14,2);
\draw[thin] (8,9) rectangle (16,10);
\draw[thick] (9,7) rectangle (12,9);
\draw[thick] (11,3) rectangle (18,7);
\draw[thick] (13,2) rectangle (26,3);
\draw[thick] (15,8) rectangle (30,9);
\draw[thick] (17,7) rectangle (20,8);
\draw[thick] (19,5) rectangle (22,7);
\draw[thick] (21,3) rectangle (24,5);
\draw[thick] (23,5) rectangle (32,8);
\draw[thick] (25,3) rectangle (34,5);
\draw[thick] (27,1) rectangle (74,3);
\draw[thick] (29,12) rectangle (62,19);
\draw[thick] (31,8) rectangle (38,10);
\draw[thick] (33,5) rectangle (40,8);
\draw[thick] (35,4) rectangle (46,5);
\draw[thick] (37,10) rectangle (54,11);
\draw[thick] (39,8) rectangle (42,10);
\draw[thick] (41,6) rectangle (44,8);
\draw[thick] (43,5) rectangle (48,6);
\draw[thick] (45,3) rectangle (50,4);
\draw[thick] (47,6) rectangle (52,10);
\draw[thick] (49,4) rectangle (56,6);
\draw[thick] (51,11) rectangle (60,12);
\draw[thick] (53,23) rectangle (106,25);
\draw[thick] (55,6) rectangle (58,11);
\draw[thick] (57,3) rectangle (78,6);
\draw[thick] (59,19) rectangle (68,20);
\draw[thick] (61,6) rectangle (64,12);
\draw[thick] (63,12) rectangle (70,14);
\draw[thick] (65,14) rectangle (66,19);
\draw[thick] (67,20) rectangle (76,23);
\draw[thick] (69,14) rectangle (72,20);
\draw[thick] (71,6) rectangle (98,14);
\draw[thick] (73,15) rectangle (80,20);
\draw[thick] (75,14) rectangle (84,15);
\draw[thick] (77,22) rectangle (86,23);
\draw[densely dashed] (79,20) rectangle (82,22);
\draw[densely dashed] (81,16) rectangle (88,20);
\draw[densely dashed] (83,15) rectangle (96,16);
\draw[densely dashed] (85,21) rectangle (100,22);
\draw[densely dashed] (87,20) rectangle (90,21);
\draw[densely dashed] (89,18) rectangle (92,20);
\draw[densely dashed] (91,16) rectangle (94,18);
\draw[densely dashed] (93,18) rectangle (102,21);
\draw[densely dashed] (95,16) rectangle (104,18);
\draw[densely dashed] (97,14) rectangle (130,16);
\draw[densely dashed] (99,25) rectangle (130,26);
\draw[densely dashed] (101,21) rectangle (108,23);
\draw[densely dashed] (103,18) rectangle (110,21);
\draw[densely dashed] (105,17) rectangle (116,18);
\draw[densely dashed] (107,23) rectangle (122,24);
\draw[densely dashed] (109,21) rectangle (112,23);
\draw[densely dashed] (111,19) rectangle (114,21);
\draw[densely dashed] (113,18) rectangle (118,19);
\draw[densely dashed] (115,16) rectangle (124,17);
\draw[densely dashed] (117,19) rectangle (120,23);
\draw[densely dashed] (119,17) rectangle (125,19);
\draw[densely dashed] (121,24) rectangle (126,25);
\draw[densely dashed] (123,19) rectangle (128,24);
\draw[densely dashed] (127,16) rectangle (130,19);
\draw[densely dashed] (129,19) rectangle (130,25);
\foreach \x in {0,35,70,105,130} {\draw (\x,-0.4) -- (\x,-0.9); \node[anchor=north,font=\scriptsize] at (\x,-0.9) {$\x$};}
\foreach \y in {0,13,26} {\draw (-0.6,\y) -- (-1.6,\y); \node[anchor=east,font=\scriptsize] at (-1.6,\y) {$\y$};}
\node[anchor=north,font=\small] at (65,-3.2) {$x$};
\node[anchor=east,font=\small] at (-7,13) {$y$};
\end{tikzpicture}
\caption{The family $\Rm_1=P\cup B_0\cup(C+v)$ of Theorem~\ref{thm:A}, where $P$, $B$, $C$ are the blocks of Table~\ref{tab:coords}, $B_0=B$ and $v=(70,13)$; it has $67$ rectangles and $\nu(\Rm_1)=25$. Thin lines: $P$; thick lines: $B_0$; dashed lines: $C+v$. A rectangle $[a,b]\times[c,d]$ of Table~\ref{tab:coords} occupies $a\le x\le b$, $c\le y\le d$; the vertical scale is enlarged.}\label{fig:R1}
\end{figure}

\section{Proofs of Theorems~\ref{thm:reduction} and~\ref{thm:packages}}\label{app:red}

A \emph{marked family} $(P;L;\xi)$ is a family $P$ of rectangles of positive width and height with integer coordinates in $[0,L]$, with integers $\xi_0<\dots<\xi_{q-1}$ in $[0,L]$ (\emph{marks}) that are not endpoints of any $X_R$; the \emph{labels} of $R$ are $X(R)=\{i:\xi_i\in X_R\}$. It satisfies the \emph{Hall condition} if for every independent $I\subseteq P$ the sets $X(R)$, $R\in I$, have distinct representatives, equivalently~\cite{Hall1935} $\nu(\{R:X(R)\subseteq J\})\le|J|$ for every set $J$ of marks (compare~\cite[Lemma~5]{Bal2026} and (P4) of~\cite[Definition~2.1]{AGRR2026}). With $b=L+1$ and $[q]=\{0,\dots,q-1\}$ put, for $R=[x_1,x_2]\times[y_1,y_2]$,
\[
H_i(R)=[bx_1,bx_2]\times[b\xi_i+y_1,b\xi_i+y_2],\qquad V_i(R)=[b\xi_i+y_1,b\xi_i+y_2]\times[bx_1,bx_2],
\]
and $C(P)=\{H_i(R),V_i(R):R\in P,\ i\in[q]\}$.

\begin{lemma}[cf.\ {\cite[Lemmas~9 and~10]{Bal2026}}]\label{lem:cross}
(a) $H_i(R)\cap H_i(S)\ne\emptyset$ iff $R\cap S\ne\emptyset$ (likewise for $V_j$), and distinct horizontal (vertical) copies are disjoint. (b) $H_i(R)\cap V_j(S)\ne\emptyset$ iff $j\in X(R)$ and $i\in X(S)$. (c) Under the Hall condition, $\nu(C(P))\le q^2$.
\end{lemma}

\begin{proof}
(a) The strips $\R\times[b\xi_i,b\xi_i+L]$ are disjoint. (b) If $\xi_j\in X_R$ then $x_1+1\le\xi_j\le x_2-1$, so $[b\xi_j,b\xi_j+L]\subseteq[bx_1,bx_2]$; otherwise these intervals are disjoint. (c) For independent $I$, choose by the Hall condition distinct $c(R)\in X(R)$ for the members $H_i(R)\in I$ of each row $i$, and distinct $c(S)\in X(S)$ for the members $V_j(S)\in I$ of each column $j$. Let $M_j=\{i:\exists H_i(R)\in I,\ c(R)=j\}$ and $M'_j=\{c(S):V_j(S)\in I\}$. By (b), $M_j\cap M'_j=\emptyset$, so $|I|=\sum_j(|M_j|+|M'_j|)\le q^2$.
\end{proof}

\begin{lemma}\label{lem:prefix}
Let $F$ be a family of $n$ rectangles of positive width, $a=\nu(F)$, $s\ge1$. There are strictly increasing integer maps $\phi_1,\dots,\phi_s$ on the $x$-endpoints of $F$ and $q=(s+1)a$ integer marks avoiding their values such that, if $P$ consists of copies $F_t$ of $F$ ($x$-endpoints mapped by $\phi_t$, $y$-coordinates by increasing maps making the copies disjoint), every $R\in P$ has $X(R)\ne\emptyset$ and $P$ satisfies the Hall condition.
\end{lemma}

\begin{proof}
Let $e_1<\dots<e_r$ be the distinct $x$-endpoints of $F$, $e_0=-\infty$, $\pi_0=0$, $\pi_i=\nu(\{R\in F:\max X_R\le e_i\})$ and $\delta_i=\pi_i-\pi_{i-1}\ge0$, so $\sum\delta_i=a$. Let $c=2a+2$ and $\phi_t(e_i)=E_{i,t}=c((i-1)s+t)$. Place $\delta_i$ \emph{right marks} at $E_{i,t}+1,\dots,E_{i,t}+\delta_i$ for all $i,t$, and $\delta_i$ \emph{left marks} at $E_{i,1}-1,\dots,E_{i,1}-\delta_i$ for all $i$; these $(s+1)a$ marks are distinct and avoid all $E_{i,t}$. Since $(i,t)\mapsto E_{i,t}$ is increasing in lexicographic order, each $F_t$ has the intersection graph of $F$.

\emph{Claim.} If $S\subseteq F$ is independent and all its $x$-endpoints lie in $[e_i,e_j]$, then $|S|\le\sum_{\ell=i}^j\delta_\ell$: indeed $S$ together with a maximum independent subfamily of $\{R:\max X_R\le e_{i-1}\}$ is independent and lies in $\{R:\max X_R\le e_j\}$.

If $X_R=[e_\alpha,e_\gamma]$ then $\sum_{\ell=\alpha}^\gamma\delta_\ell\ge1$ by the claim, and the copy of $R$ in $F_t$ contains the right marks of $(\ell,t)$ for $\alpha\le\ell<\gamma$ and the left marks of $\gamma$; so $X(R)\ne\emptyset$, and every $X(R)$ is a run of consecutive marks. By Hall's theorem it suffices to show that for every independent $I\subseteq P$ and every run $J$ of marks, $I_J=\{R\in I:X(R)\subseteq J\}$ has at most $|J|$ members. We may assume $I_J\ne\emptyset$. Let $E_{i,u}$ be the smallest left and $E_{j,v}$ the largest right endpoint of members of $I_J$; then $J$ contains all marks in $[E_{i,u},E_{j,v}]$. In the copy $F_t$, the members of $I_J$ have endpoints $E_{\ell,t}$ with $\ell\ge i$ if $t\ge u$, $\ell\ge i+1$ if $t<u$, $\ell\le j$ if $t\le v$ and $\ell\le j-1$ if $t>v$. By the claim, $|I_J|\le(s-u+1)\delta_i+s\sum_{i<\ell<j}\delta_\ell+v\delta_j$, which is exactly the number of right marks of $(i,t)$ with $t\ge u$, right marks of $(\ell,t)$ with $i<\ell<j$, left marks of $j$ and right marks of $(j,t)$ with $t<v$, all of which lie in $[E_{i,u},E_{j,v}]$.
\end{proof}

A related stretching by prefix packing numbers appears in~\cite[Section~4.1]{Anon2026}.

\begin{proof}[Proof of Theorem~\ref{thm:reduction}]
Let $n=|\T|$. We may assume that $\T$ has integer coordinates: replacing the distinct coordinates on each axis by their ranks preserves all equalities and inequalities between endpoints, hence the contacts, the intersection graph and $\nu(\T)$. Reflect $\T$ in the diagonal (it then touches only along vertical sides), apply Lemma~\ref{lem:prefix} and translate to nonnegative integers. Members sharing a mark are disjoint, since marks are not endpoints. By Lemma~\ref{lem:cross}(c), $\nu(C(P))\le q^2$. $C(P)$ is triangle-free: distinct rows (columns) are disjoint and each row (column) is a copy of the triangle-free family $P$, so a triangle would consist, up to symmetry, of two intersecting $H_i(R),H_i(R')$ and some $V_j(S)$, and then $j\in X(R)\cap X(R')$ by Lemma~\ref{lem:cross}(b), although $R$ and $R'$ share no mark. The weight $1/2$ gives $\tau\ge\nu^*\ge|C(P)|/2=qsn$, so $\nu^*/\nu\ge sn/q=\frac{s}{s+1}\cdot\frac{n}{\nu(\T)}=\frac{n}{\nu(\T)}-\frac{n}{(s+1)\nu(\T)}$, which is at least $n/\nu(\T)-\varepsilon$ once $s+1\ge n/(\varepsilon\,\nu(\T))$.
\end{proof}

\begin{lemma}[contact representation]\label{lem:private}
Let $Q$ be a family of rectangles of positive width and height in which any two intersecting members meet in a set with nonempty interior and every member $R$ has a \emph{private vertical transversal}, that is, a segment $\sigma_R=\{x_R\}\times Y_R$ with $x_R$ in the interior of $X_R$ that meets no other member. Then there are integers $h^-_R<h^+_R$ such that the rectangles $R'=[h^-_R,h^+_R]\times Y_R$ have pairwise disjoint interiors, $R'\cap S'\ne\emptyset$ iff $R\cap S\ne\emptyset$, and then $R'\cap S'$ is a vertical segment of positive length. Consequently $|Q|\le\beta\,\nu(Q)$.
\end{lemma}

\begin{proof}
Choose $\epsilon>0$ such that each strip $[x_R-2\epsilon,x_R+2\epsilon]\times Y_R$ lies in $R$ and meets no other member, and split $R$ into the arms $R^l=[\min X_R,x_R-\epsilon]\times Y_R$ and $R^r=[x_R+\epsilon,\max X_R]\times Y_R$.

\emph{Step 1: for $R\ne S$, $R\cap S\ne\emptyset$ iff $R^r\cap S^l\ne\emptyset$ or $R^l\cap S^r\ne\emptyset$.} The convex set $R\cap S$ misses the strips of $R$ and $S$, so it lies in one arm of each. If it lay in $R^r\cap S^r$ with, say, $x_R\le x_S$, a point $(x,y)\in R\cap S$ would give $x_S\in X_R$ and $(x_S,y)\in R\cap\sigma_S$; the case $R^l\cap S^l$ is symmetric.

\emph{Step 2: if right arms $R_1^r,R_2^r$ both meet a left arm $S^l$, then $Y_{R_1}\cap Y_{R_2}=\emptyset$} (and symmetrically). Since $\sigma_S$ misses $R_1$, $\max X_{R_1}<x_S$; since $\sigma_{R_1}$ misses $S$, $x_{R_1}<\min X_S$; and $\min X_S\le\max X_{R_1}$. So $\min X_S\in X_{R_1}$, and $\min X_S>x_{R_1}+2\epsilon$ since $S$ meets $R_1$ but misses its strip; likewise for $R_2$; a common $y\in Y_{R_1}\cap Y_{R_2}$ would give $(\min X_S,y)\in R_1^r\cap R_2^r$, contradicting Step~1.

Let the \emph{arm graph} $\mathcal A$ have the $2|Q|$ arms as vertices, arms of distinct members being adjacent if they intersect; by Step~1 it is bipartite between left and right arms. Write $J_\gamma$ for the $y$-projection of an arm $\gamma$.

\emph{Step 3: along a path $\gamma_0\gamma_1\dots\gamma_t$ in $\mathcal A$, $J_{\gamma_i}\cap J_{\gamma_k}=\emptyset$ for $|i-k|\ge2$.} By Step~2, $J_i\cap J_{i+2}=\emptyset$; say $J_0<J_2$. If $J_i<J_{i+2}$, then $\min J_{i+1}\le\max J_i<\min J_{i+2}$, and $J_{i+3}$, which meets $J_{i+2}$ and misses $J_{i+1}$, lies above $J_{i+1}$. So $J_i<J_{i+2}$ for all $i$, $\max J_i$ increases, and $\min J_k>\max J_{k-2}\ge\max J_i$ for $k\ge i+2$.

Consequently, for a component $K$ of $\mathcal A$: (i) two arms of $K$ with intersecting $y$-projections are adjacent; (ii) the two arms of one member lie in different components; (iii) for every $c$ the arms of $K$ whose projections contain $c$ are pairwise adjacent, hence at most two, so the section $K_c$ of $\bigcup K$ at height $c$ is empty or a closed interval; and $Y(K)=\bigcup_{\gamma\in K}J_\gamma$ is an interval.

\emph{Step 4: an acyclic order.} For components $K\ne K'$ and $c\in Y(K)\cap Y(K')$ the intervals $K_c,K'_c$ are disjoint, and the side of $K_c$ relative to $K'_c$ does not depend on $c$ (sections are constant between consecutive endpoints of projections and, arms being closed, only grow at an endpoint). Write $K\prec K'$ if $K_c$ lies left of $K'_c$. In a shortest directed cycle $K_1\prec\dots\prec K_r\prec K_1$ ($r\ge3$), let $K_i$ minimise $c=\max Y(K_i)$; then $c\in Y(K_{i-1})\cap Y(K_i)\cap Y(K_{i+1})$, so $K_{i-1}\prec K_{i+1}$, giving a contradiction for $r=3$ and a shorter cycle for $r\ge4$. Let $h$ be an injective integer labelling of the components with $K\prec K'\Rightarrow h(K)<h(K')$.

\emph{Step 5.} Let $\lambda(R),\rho(R)$ be the components of $R^l,R^r$; by (ii) they differ and $\lambda(R)\prec\rho(R)$. Put $h^-_R=h(\lambda(R))$, $h^+_R=h(\rho(R))$. If $R^r\cap S^l\ne\emptyset$ then $\rho(R)=\lambda(S)$ and $\lambda(R)\ne\rho(S)$ (else $h^-_R<h^+_R=h^-_S<h^+_S=h^-_R$), so $R'\cap S'=\{h(\rho(R))\}\times(Y_R\cap Y_S)$, a segment of positive length. If $R\cap S=\emptyset$ and $Y_R\cap Y_S\ne\emptyset$, say $X_R$ left of $X_S$, then $\rho(R)\ne\lambda(S)$ by (i) and $\rho(R)\prec\lambda(S)$, so $h^+_R<h^-_S$ and $R'\cap S'=\emptyset$. Interiors are disjoint in all cases. Reflecting $\{R'\}$ in the diagonal gives a horizontal-contact family with the intersection graph of $Q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packages}]
Recall that $R$ \emph{crosses} a port $\Pi$ if $X_\Pi\subsetneq X_R$ and $Y_R\subsetneq Y_\Pi$~\cite[Section~2]{AGRR2026}. (b) With $P$ as in the proof of Theorem~\ref{thm:reduction}, replace each mark $\xi_i$ by the port $\Pi_i=[\xi_i-\theta,\xi_i+\theta]\times Y_\Omega$, $0<\theta<1/2$ (so that the ports are pairwise disjoint, as distinct marks are distinct integers), inside a container $\Omega$ whose $y$-projection strictly contains those of all members. Then $R$ crosses $\Pi_i$ iff $i\in X(R)$ and is disjoint from it otherwise, which gives (P0)--(P4) of~\cite[Definition~2.1]{AGRR2026}. (a) Let $\K$ be the family of the $n$ rectangles of the package and $\Pi_1,\dots,\Pi_k$ its ports. By (P4), $\nu(\K)\le k$. For $R\in\K$ crossing a port $\Pi_j$ (by (P1)), the set $X_{\Pi_j}\times Y_R$ meets no other member by (P0) and (P2). Enlarge all members by a small $\delta$ (less than half of every port width, and $3\delta$ less than every gap between disjoint members); this keeps the intersection graph, makes intersections have interior, and the vertical line through the midpoint of $X_{\Pi_j}$ remains a private transversal of the enlarged $R$. Lemma~\ref{lem:private} gives $|\K|\le\beta\nu(\K)\le\beta k$. Finally (a) and (b) give $\sup n/k=\sup_\T\sup_s\frac{s}{s+1}|\T|/\nu(\T)=\beta$.
\end{proof}

\section{Upper bounds}\label{app:upper}

\begin{lemma}\label{lem:tw}
For a horizontal-contact family $\T$, $G(\T)$ is planar, triangle-free and has no subgraph isomorphic to the reduced Thomas--Walls graph $\TW'_3$ of~\cite{DvorakVenters2019} (described in the proof).
\end{lemma}

\begin{proof}
Three pairwise intersecting members would have $y$-projections pairwise meeting in one point, which is impossible; joining an interior point of each member to the midpoints of its (pairwise disjoint) contact segments gives a plane drawing. Orient edges upwards. In every $4$-cycle one pair of opposite vertices has equal $y$-projections and the other pair has disjoint $y$-projections: two sources and two sinks force two members with bottoms on a common line to have intersecting interiors, a source adjacent to the sink is impossible, and an opposite source $s$ and sink $t$ force equal projections of the middle vertices and $\max Y_s<\min Y_t$. So opposite vertices of a $4$-cycle never have projections meeting in exactly one point, while adjacent ones always do. Following~\cite{DvorakVenters2019} ($T_1=K_4$; $T_{k+1}$ is $T_k-u_1u_3$, for an edge $u_1u_3$ in two triangles, plus $x,y,z$ and $u_1x,u_3y,u_3z,xy,xz,yz$; $T'_k=\TW'_k$ removes the two interface edges), $\TW'_3$ consists of a $4$-cycle $a_1a_2a_3a_4$, vertices $x,y,z$ with $a_1x,a_3y,a_3z,xy,xz$, and $x',y',z'$ with $yx',zy',zz',x'y',x'z'$. In the $4$-cycle $a_3yxz$, $Y_{a_3}=Y_x$ would make $Y_{a_1}\cap Y_{a_3}$ a single point, so $Y_y=Y_z$; then in the $4$-cycle $zy'x'z'$, $Y_z\cap Y_{x'}=Y_y\cap Y_{x'}$ is a single point, a contradiction.
\end{proof}

Lemma~\ref{lem:tw} is close to the argument of Shmalo~\cite[Lemma~10, Corollary~11, Lemma~12 and Theorem~3]{Shmalo2026} for traces of rectangles on horizontal lines. The bound $\beta<3$ can also be read off from~\cite[Theorem~3 and its proof]{Shmalo2026}: in a horizontal-contact family, members whose $y$-projections overlap in an interval of positive length are disjoint, so after placing one horizontal line strictly between any two consecutive $y$-endpoints, the traces of the members on these lines are pairwise disjoint, and~\cite[Theorem~3 and its proof]{Shmalo2026} gives $\beta<3$.

A pair $R,S$ is a \emph{crossing} if $X_S\subsetneq X_R$ and $Y_R\subsetneq Y_S$ ($R$ the horizontal bar, $S$ the vertical bar); a family is \emph{cross-free} if it has no crossing pair.

\begin{lemma}\label{lem:crossfree}
Let $\F$ be a cross-free triangle-free family with pairwise distinct left/right endpoints and pairwise distinct bottom/top endpoints. Then $G(\F)$ is planar.
\end{lemma}

\begin{proof}
If $R\subseteq S$, then $S$ is the only neighbour of $R$ (a point of $R\cap Z$, $Z\ne R,S$, would lie in three members), so we may delete contained members. Let the \emph{cells} be the rectangles between consecutive $x$-endpoints and consecutive $y$-endpoints, adjacent when they share a side; the cell graph $\Gamma$ is a grid graph. For intersecting $R,S$ the \emph{lens} $R\cap S$ is a block of cells; lenses of one member are pairwise disjoint, and a cell of $R$ in no lens of $R$ is \emph{free}. For a lens $\Lambda$ of $R$, the cells of $R$ outside $\Lambda$ meeting $\Lambda$ form a frame of at most four strips (left, right, below, above) around $\Lambda$; they are free, and the frame is nonempty and connected unless it is exactly the two rows or the two columns, which would make $R,S$ a crossing, or empty, which would mean $R\subseteq S$. Rerouting paths around lenses through frames shows that the free cells of each member form a nonempty connected subgraph of $\Gamma$. Order $\F$ linearly and let the region $D_R$ consist of the free cells of $R$ and the lenses $R\cap S$ with $S$ after $R$. These sets are disjoint and connected, and for intersecting $R$ before $S$ the lens $R\cap S\subseteq D_R$ contains a cell adjacent to a free cell of $S$. Contracting the regions $D_R$ shows that $G(\F)$ is a minor of $\Gamma$.
\end{proof}

\begin{theorem}\label{thm:upper}
Every finite triangle-free family $\F$ of rectangles satisfies $\tau(\F)\le\frac{3+\beta}{2}\nu(\F)$, and $\beta\le3/(1+\gamma_3)<3$, where $\gamma_3>0$ is the constant of~\cite[Theorem~2]{DvorakVenters2019} for $k=3$.
\end{theorem}

\begin{proof}
The bound on $\beta$ is Lemma~\ref{lem:tw} with~\cite[Theorem~2]{DvorakVenters2019}, which applies since a subgraph isomorphic to $\TW'_3$ is required for a clean Thomas--Walls $3$-tube. After a small perturbation, coordinates are in general position and intersections have interior. Cliques have size at most $2$, so $\tau=|\F|-\mu$ with $\mu$ the matching number, and by the Tutte--Berge formula~\cite{LovaszPlummer} $\tau=\sum_K\lceil|K|/2\rceil$ over the components $K$ of $G(\F)-W$ for some set $W$ of members; since $\sum_K\nu(K)\le\nu(\F)$ and $\lceil|K|/2\rceil\le(|K|+1)/2$, it suffices to prove $|\F'|\le(3+\beta)\nu(\F')-1$ for every nonempty subfamily $\F'$. Let $\Hc$, $\Vc$ be the members that are the horizontal, resp.\ vertical, bar of a crossing, $\Nc$ the rest; these partition $\F'$, since a member in $\Hc\cap\Vc$ forms a triangle. The families $\Hc\cup\Nc$ and $\Vc\cup\Nc$ are cross-free (the vertical bar of a crossing lies in $\Vc$), so Lemma~\ref{lem:crossfree} and the Steinberg--Tovey bound~\cite{SteinbergTovey1993} give $|\Hc|+|\Nc|\le3\nu(\F')-1$ and $|\Vc|+|\Nc|\le3\nu(\F')-1$. If $\F'$ has no crossing, this already gives the claim. Otherwise every $R\in\Hc$ has a private vertical transversal within $\Hc$ (through the interior of $X_S$ for a vertical bar $S$ crossing $R$; another member of $\Hc$ meeting it would form a triangle with $R,S$), so Lemma~\ref{lem:private} gives $|\Hc|\le\beta\nu(\F')$, and likewise $|\Vc|\le\beta\nu(\F')$. Adding the four inequalities proves the claim.
\end{proof}

\section{Checksums of the certificates}\label{app:sha}

{\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
file & SHA-256\\
\midrule
specification of the width certificates & \texttt{853844ac9bd2e143076fbc6a3dfef975f3944aafc32d79bbabf1b7d2f1099be8}\\
labels, $w=6$ (gzip) & \texttt{fef2ae35aa5475c5ffd73574c4cc17a8f75fccba0bfe239a30dc64791549fe3a}\\
labels, $w=7$ (gzip) & \texttt{865d5a8bf456c9d090668515638c903f22e24c34dff6b7aa3a05082dcfa82d7c}\\
labels, $w=8$ (gzip) & \texttt{209b4643d949e38f0502a20b4ffb73351db693f392916efc7ab5204f4b221d58}\\
closure checker (C source) & \texttt{b4ce4c85a84e1d48759df0d9846f57a5cb44a192fa3e37225aa29dabdbada329}\\
explicit family: rectangles (gzip) & \texttt{5c71f594d0691ec8d5abe11c5453ed0c88bcff61e46d6338e4aa51ea9830d720}\\
explicit family: matching (gzip) & \texttt{baea3374f4581a337bd524c437746dd2e4822dcddd462520519a7169134c9a41}\\
explicit family: checker (Python) & \texttt{1bf9c4ce3695c2b5f06f3ae185cd94eed51595cfc3a45cab17f7bf8025ca0896}\\
\bottomrule
\end{tabular}}

\end{document}